\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.08in,letterpaper]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Nonvanishing in prescribed slope classes for CM division logarithms and Hecke L-values},pdfauthor={Jannik Wappler}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{\mathbb G}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\vl}{v_\ell}
\newcommand{\wt}{\widetilde}
\numberwithin{equation}{section}
\newcommand{\Sha}{\operatorname{Sha}}
\allowdisplaybreaks
\begin{document}
\begin{center}
{\LARGE\bfseries Nonvanishing in prescribed slope classes\\[3pt]
for CM division logarithms and Hecke \(L\)-values\par}
\medskip
{\large Jannik Wappler\par}
\medskip
\begin{minipage}{0.91\linewidth}
\small\itshape This paper was produced with substantial assistance from AI systems
(OpenAI Codex and Anthropic Claude Code), which carried out exploration,
proof drafting, computation and writing under the author's direction.
Three separate AI audits examined the logarithmic theorem in the
Gaussian case, its general proof, and the critical-value theorem
with its arithmetic consequences, respectively. The work has not
yet been checked by a human expert.
\end{minipage}\par
\smallskip
{\small Version 2\par}
\end{center}
\begin{abstract}
Let \(p,\ell\) be distinct odd primes of good reduction for an elliptic
curve over \(\Q\) with CM, and suppose \(p\) splits in the CM field.
At level \(p^r\) we prescribe an odd character on the CM units
and the ratio of the two wild exponents modulo
\(p^{\lfloor2r/3\rfloor-C}\), leaving the remaining tame part free.
For \(\ell\nmid p-1\), every unit ratio occurs with
\(L(\bar\psi\chi,1)/\Omega\) a unit at a chosen place over \(\ell\),
where \(\psi\) is the CM character. This includes inert \(\ell\).
Burungale--Flach then gives finite Mordell--Weil and
Tate--Shafarevich groups for the corresponding CM component,
with trivial localization of the latter at that coefficient prime.
The proof counts zeros on a translated torsion subgroup.
The same count bounds the valuation of a character sum of
\(\ell\)-adic logarithms of division values under a condition
on the special fibre. For \(y^2=x^3-34^2x\) at \(p=61\),
the critical-value theorem works with \(C=1\) for both odd signs.
Simultaneous nonvanishing of both Hecke factors in every class
remains open.
\end{abstract}

\section{The slope problem}
We study two quantities on the same division tower. Theorem~\ref{th:main}
concerns logarithms of division values. Theorem~\ref{th:critical}
concerns a single critical Hecke value, and
Corollary~\ref{cor:sha} gives its arithmetic consequence.
The two proofs share a counting argument.

A character in a split CM division tower has two wild exponents.
When both are units, their ratio records a direction of ramification.
We ask how finely one can prescribe this direction at a given level
while retaining nonvanishing.
The proof uses the freedom to vary the character away from a small
subgroup. Prescribing one further digit of the ratio multiplies the
number of translates in a rational function by \(p\) and divides the
number of available test points by \(p^2\). This accounts for the
exponent \(2/3\).

\subsection{Division fields and characters}
Let \(E/\Q\) have complex multiplication by the full ring \(\OO=\OO_K\)
of an imaginary quadratic field \(K\). Identify endomorphisms with their
scalars on invariant differentials. Write \(\mu=\OO^\times\), \(w=|\mu|\).
Take distinct odd primes \(p,\ell\) of good reduction with \(p\) split in
\(K\). Fix an ordering of the primes above \(p\). Put
\[
 m=p^r,\quad q=p^{r-1},\quad L_r=K(E[m]),\qquad
 H=\Gal(L_r/K)=(\OO/m\OO)^\times\simeq ((\Z/m)^\times)^2 .
\]
Here and below \(\Z/n\) means \(\Z/n\Z\).
Choose an \(\OO/m\OO\)-generator \(Q_r\) of \(E[m]\).

We recall why the image is full. All endomorphisms are defined over
\(K\), by their action on differentials. The complex lattice description
gives rank one over \(\OO/m\OO\). At each place over \(p\) the two
idempotents split the \(p\)-divisible group of the good model into
height-one factors. The factor of dimension zero is \'etale, so inertia
acts trivially on it. The determinant is cyclotomic by the Weil pairing,
and inertia over \(\Q_p\) surjects onto \((\Z/m)^\times\) through this
character. The two places interchange the factor acting on the tangent
space. Thus the image contains both axes. Also \(\ell\) is unramified
in \(K\), since good inertia acts trivially on the \(p\)-adic Tate module
and hence on its endomorphism subring \(\OO\), whose field of definition
is \(K\). In particular \(\ell\nmid w\) (the only odd exception could
be \(3\) in \(\Q(\sqrt{-3})\)). We have \(w\mid p-1\).

Fix embeddings for the division values and the character values into
\(\overline{\Q}_\ell\), and normalize \(\vl(\ell)=1\).
Choose compatible primitive roots \(\zeta_q\). The wild subgroup
\(W\) has additive coordinates \((X,Y)\in(\Z/q)^2\) via
\(((1+p)^X,(1+p)^Y)\). Write
\[
 \chi|_W(X,Y)=\zeta_q^{AX+BY}.
\]
The tame subgroup consists of pairs of Teichm\"uller lifts and contains
\(\mu\). For \(A,B\) units the slope is \(B/A\in(\Z/q)^\times\).

\subsection{The condition on the special fibre}
Let \(U\in K(E)^\times\) satisfy
\[
 U(O)=1,\qquad U(-P)=U(P)^{-1},\qquad
 \operatorname{supp}(\divi U)=\mathcal B\subset E[M]\setminus\{O\},
 \qquad (M,p\ell)=1 .
\]
Set \(U_r=U(Q_r)\). Let \(k\) be the residue field of \(K\) at the chosen
place above \(\ell\), so \(t=|k|\) is \(\ell\) or \(\ell^2\).
Let \(\pi\in\OO\) induce
the \(t\)-power Frobenius on the reduction \(\wt E\).
Indeed Frobenius commutes with the reduced CM ring, whose centralizer
in the rational endomorphism algebra is \(K\), also in the quaternionic
case. Integrality and maximality give \(\pi\in\OO\)
\cite{Silverman}. Define on \(\wt E\)
\begin{equation}\label{eq:R}
 R=\overline{\frac{U\circ[\pi]-U^t}{\ell U^t}},\qquad
 R_\eta(P)=\sum_{u\in\mu}\overline{\eta(u)}^{-1}R([u]P).
\end{equation}
Bars here mean reduction. We prescribe an odd character
\(\eta:\mu\to\overline{\Q}_\ell^\times\), so \(\eta(-1)=-1\).
Our explicit hypothesis is
\begin{equation}\label{eq:unit}
 R_\eta\ne0 \quad\text{in }\overline{k}(\wt E).
\end{equation}
The function is odd, hence nonconstant under this hypothesis.
Put \(\delta=\deg(\divi_\infty R_\eta)\), counting multiplicities.
Section~\ref{sec:red} justifies the reduction and gives a pole test.

\subsection{Statement}
For a unit at all places over \(\ell\) define
\[
 A_\chi(x)=\sum_{g\in H}\chi(g)^{-1}\log_\ell(gx),\qquad
 c=\vl((p-1)^2).
\]
We use the logarithm zero on roots of unity. Take \(j\ge1\)
so that powering by any exponent \(b\equiv1\bmod (p-1)p^j\)
fixes the chosen place of \(\Q(\mu_{(p-1)q})\) for all large \(r\).
Here \(\mu_n\) denotes the group of \(n\)-th roots of unity.
For example choose \(f\) with \(\ell^f\equiv1\) modulo \(p\)
and the prime-to-\(\ell\) part of \(p-1\), and take
\(j=v_p(\ell^f-1)\). Indeed the powers of \(\ell^f\) generate
\(1+p^j\Z_p\) topologically by the binomial theorem. On roots of
unity of order prime to \(\ell\) these powers act by Frobenius powers,
and \(b\) acts trivially on the \(\ell\)-part.
Choose an integer \(C\ge0\) with
\begin{equation}\label{eq:C}
 p^{3C}>p^j\delta,\qquad h=\lfloor 2r/3\rfloor-C .
\end{equation}

\begin{theorem}\label{th:main}
Assume \eqref{eq:unit}. For all \(r\) large enough that the choice
of \(j\) in \S1.3 is valid and \(j\le h\le r-1\), and for every \(s\in(\Z/p^h)^\times\),
there is a character \(\chi\) of \(H\) such that
\[
 \chi|_\mu=\eta,\qquad A\equiv1\pmod{p^j},\qquad
 B\equiv sA\pmod{p^h},\qquad
 1\le\vl(A_\chi(U_r))\le1+c .
\]
In particular both wild exponents are units. For fixed data this gives
at least \(\varphi(p^h)\gg m^{2/3}\) distinct slopes for all large \(r\).
\end{theorem}

When \(U_r\) is a global unit we give an integral version in
Section~\ref{sec:int}, including the precise effect of normalizing \(A\)
to one. The logarithm estimate itself is for the original character.

\section{Reduction and proof of the theorem}\label{sec:red}
\subsection{The Frobenius quotient}
Over an unramified extension splitting \(E[M]\), the points of
\(\mathcal B\) give disjoint sections of the good model, all distinct
from \(O\). The special fibre is irreducible, and evaluation at \(O\)
shows that the vertical multiplicity of \(U\) is zero. Thus \(U\)
is invertible away from these sections. The endomorphism \([\pi]\)
extends to the good model. Its reduction is Frobenius, and \(U\)
is defined over the local base with residue field \(k\). Hence
\(U\circ[\pi]\equiv U^t\bmod\ell\) off the support on the special
fibre. Thus \(R\) is defined there and has poles only in
\(\wt{\mathcal B}\). Replacing \(U\) by its inverse negates \(R\),
proving oddness. Every \(gU_r\) is an \(\ell\)-unit by injectivity
of reduction on prime-to-\(\ell\) torsion.

\begin{lemma}
At the reduction of a simple zero or pole of \(U\), the pole order
of \(R\) is \(t-1\). Its derivative with respect to a nonvanishing
invariant differential has pole order \(t\).
\end{lemma}
\begin{proof}
After inversion take a simple zero \(T\). Frobenius permutes the
divisor with multiplicities, and \([\pi]T\) is exactly the corresponding
conjugate section by injectivity on \(E[M]\).
Use \(z=U\) as a parameter along \(T\) over the unramified base.
Then \(U\circ[\pi]\) has zero constant term, is congruent to
\(z^t\) modulo \(\ell\), and has linear coefficient \(\pi\) times a unit
by pullback of invariant differentials. The scalar \(\pi\) has valuation
one. Indeed its differential reduces to zero, and its norm is \(t\),
which is \(\ell\) in the split case and \(\ell^2\) in the inert case.
Thus \((U\circ[\pi]-z^t)/\ell\) reduces to a series of order one.
Division by \(z^t\) proves the first assertion. As \(\ell\nmid t-1\),
differentiation raises the pole order by one.
\end{proof}

Let \(\sigma\in H\) be arithmetic Frobenius at the chosen place.
The extension is unramified there, and \(\sigma\) acts by \([\pi]\)
on \(E[m]\). For \(g\in H\) write
\(L(g)=\ell^{-1}\log_\ell(gU_r)\), integral by unramifiedness.
For \(x\equiv1\bmod\ell\) in this completion,
\(\log_\ell x\equiv x-1\bmod\ell^2\) since \(\ell\) is odd.
Applying this to \((\sigma gU_r)/(gU_r)^t\) gives
\begin{equation}\label{eq:log}
 R(\widetilde{gQ_r})=\overline{L(\sigma g)-tL(g)}.
\end{equation}

\subsection{Forcing a slope}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Set \(a=r-h\) and use the following subgroups in \(W\).
\[
 D_1=\{(-sY,Y):Y\in p^{a-1}\Z/q\},\qquad
 D_2=\{(X,0):X\in p^{r-1-j}\Z/q\}.
\]
The definition of \(D_1\) is independent of the lift of \(s\).
Write \(D'=D_1D_2\) and \(D=\mu D'\). These are direct products
with \(|D'|=p^{h+j}\). Let \(\theta\) equal \(\eta\) on \(\mu\),
be trivial on \(D_1\), and take value \(\zeta_q^X\) on \((X,0)\in D_2\).
A character extends \(\theta\) exactly when it satisfies the three
character conditions of the theorem. Extensions exist by finite
abelian duality. All values of \(\theta\) have order prime to \(\ell\).

Both subgroups \(D_i\) act trivially on \(E[p^a]\), since \(h\ge j\)
and \((1+p)^{p^{a-1}}\equiv1\bmod p^a\).
Write \(X_0=\wt Q_r\), and on \(\wt E\) form the single function
\[
 F(Z)=\sum_{d\in D'}\overline{\theta(d)}^{-1}R_\eta(dX_0+Z).
\]
Here \(dX_0\) uses the torsion action only. The poles of \(R_\eta\)
lie in \(\wt E[M]\). Two different shifts have nonzero \(p\)-primary
difference since \(X_0\) generates the module. Their pole sets are
therefore disjoint, and \eqref{eq:unit} gives \(F\) pole degree
\(p^{h+j}\delta>0\).

For every \(Z\in\wt E[p^a]\), the point \(X_0+Z\) still generates
\(\wt E[m]\), since \(a<r\). Thus it equals \(\widetilde{gQ_r}\)
for some \(g\), and none of the terms has a pole there. On this grid
\(dX_0+Z=d(X_0+Z)\), so
\[
 F(Z)=\sum_{d\in D}\overline{\theta(d)}^{-1} R(\widetilde{dgQ_r}).
\]
A nonzero rational function on a complete curve has as many zeros
as poles with multiplicities. Here the number of grid points satisfies
\[
 p^{2a}=p^h p^{2r-3h}\ge p^h p^{3C}>p^{h+j}\delta .
\]
Hence some displayed sum is nonzero. Put
\(P(g)=\sum_{d\in D}\theta(d)^{-1} L(dg)\).
By \eqref{eq:log} and commutativity the sum reduces from
\(P(\sigma g)-tP(g)\), so \(P\) takes a unit value.

Finally use orthogonality in characteristic zero.
\[
 P(g)=\frac{1}{[H:D]}
       \sum_{\chi|_D=\theta}\chi(g)\,\frac{A_\chi(U_r)}{\ell}.
\]
Indeed the inner character sum after expansion vanishes off \(gD\)
and gives the weight \(\theta(d)^{-1}\) at \(gd\) after division.
Since \([H:D]=(p-1)^2q^2/(wp^{h+j})\) has valuation \(c\), at least
one coefficient \(A_\chi(U_r)/\ell\) has valuation at most \(c\).
All are integral. This argument allows ramified character values
even when division by the index in the residue field is impossible.
Distinct classes of \(s\) give distinct slopes, proving the count.
\end{proof}

\section{Integral consequences}\label{sec:int}
Assume here that \(U_r\) is a global unit. Use additive notation for
\(\Lambda=\OO_{L_r}^\times/\text{torsion}\) and write \(x\) for the
class of \(U_r\). Extend \(A_\chi\) rationally to \(\Q\otimes\Lambda\).
For a character supplied by Theorem~\ref{th:main}, set
\[
 J=\ker\chi,\quad n=|H/J|,\quad F_\chi=\Q(\chi),\quad
 N_J=\sum_{g\in J}g,\qquad
 v=\left(\prod_{\substack{d\mid n\\d\ {\rm odd\ prime}}}
 (1-\tau_d)\right) N_J x ,
\]
where \(\tau_d\) lifts an element of order \(d\) in the cyclic quotient.
Changing the lift of a fixed element leaves \(v\) unchanged, since
\(J\) fixes \(N_J x\). In particular \(J\) fixes \(v\).
In the character decomposition of its span, the factors kill characters
trivial on any subgroup of odd prime order. The unique element of order
two in \(H/J\) is represented by \([-1]\), which acts by negation on
\(x\). Thus only faithful characters of the quotient survive.

Since \(A_\chi(gx)=\chi(g)A_\chi(x)\),
\begin{equation}\label{eq:v}
 A_\chi(v)=|J|\prod_{d}(1-\chi(\tau_d)) A_\chi(U_r)\ne0.
\end{equation}
All faithful characters are Galois conjugate. Consequently
\(\Q[H]v\) identifies with \(F_\chi v\) by \(g\mapsto\chi(g)\)
(the faithful factor of the cyclic group algebra is the cyclotomic
field). The lattice \(\mathcal M=\Lambda\cap F_\chi v\) is stable
under \(\Z[\chi(H)]=\OO_{F_\chi}\) and has rank one over this ring.
Changing the generator of the order-\(d\) subgroup to its \(a\)-th
power, with \(d\nmid a\), multiplies \(v\) by the cyclotomic unit
\((1-\chi(\tau_d)^a)/(1-\chi(\tau_d))\). Thus the depth defined
below is independent of all these choices.
At the chosen prime \(\lambda\mid\ell\) of \(F_\chi\), define
\[
 \operatorname{depth}_\lambda(v)=
 \frac{\max\{k\in\Z_{\ge0}:v\in\lambda^k\mathcal M_\lambda\}}
 {e(\lambda/\ell)} .
\]

\begin{proposition}
The faithful vector has \(\operatorname{depth}_\lambda(v)\le 2c\).
This bound persists when the first wild exponent is normalized to one
by a power preserving the tame character and the chosen place.
\end{proposition}
\begin{proof}
In \eqref{eq:v} the loss beyond the logarithm is
\[
 c-\vl(n)+\frac{\mathbf 1_{\ell\mid n}}{\ell-1}\le c ,
\]
by the valuation of \(1-\zeta_\ell\). On the other hand \(A_\chi\)
maps \(\Lambda\) to elements of valuation at least one, and is
\(F_\chi\)-linear on \(F_\chi v\) for the chosen embedding. Localizing
only divides by scalars that are units at \(\lambda\). Thus
\(1+\operatorname{depth}_\lambda(v)\le\vl(A_\chi(v))\le 1+2c\).

Choose \(b\equiv A^{-1}\bmod q\), \(b\equiv1\bmod p-1\).
Then \(b\equiv1\bmod (p-1)p^j\), so the corresponding automorphism
\(\sigma_b\) fixes \(\lambda\). The character \(\chi^b\) has the same
kernel, and we use the same \(\tau_d\). The vector and underlying
lattice are unchanged. The scalar identification is twisted by
\(\sigma_b\), preserving the filtration at \(\lambda\).
This does not require the logarithm sums to be Galois conjugate.
\end{proof}

\begin{corollary}
Let \(e\in\Q[H]\) and let \(N_0\) be a positive integer such that
\(N_0 e x\in\Lambda\). For the successful character and its normalization,
\[
 \vl\bigl(\chi(e)/q\bigr)\ge-\vl(N_0)-c ,
\]
where \(\chi\) is extended linearly to the group algebra.
\end{corollary}
\begin{proof}
The valuation of \(A_\chi(N_0 e x)=N_0\chi(e) A_\chi(U_r)\)
is at least one. Apply Theorem~\ref{th:main} and use \(\vl(q)=0\).
Rationality gives \(\chi^b(e)=\sigma_b(\chi(e))\), of the same
valuation at the fixed place.
\end{proof}

\section{Critical Hecke values}\label{sec:crit}
We keep the curve, field, primes and character coordinates of
\S1.1. Fix an odd \(\eta\) as in \S1.2. The next theorem uses
a different rational function, so no choice of \(U\) or test
\eqref{eq:unit} is needed. Indeed replacing \(U\) by \(U^{-1}\)
preserves every hypothesis on it and negates \(R_\eta\) and
\(A_\chi(U_r)\), while the Hecke value below is unchanged.
This rules out a universal nonzero proportionality independent of
\(U\). In the Coates--Wiles method one instead encounters logarithmic
derivatives of specified power series \cite{CW,RubinNotes}.

\subsection{Characters and normalization}
Use the complex embedding giving the CM action on differentials.
Since the CM \(j\)-invariant is rational, the class polynomial theorem
gives class number one. For a N\'eron differential \(\omega\) let
\(\Omega\OO\) be its period lattice. Write
\(P_\omega:\mathbb C/\Omega\OO\to E(\mathbb C)\)
for the uniformization pulling \(\omega\) back to \(dz\), and set
\(Q=P_\omega(\Omega/m)\). Fix a place \(\lambda\) on the algebraic
numbers above \(\ell\), extending the choices for torsion and character
values. Reduction modulo \(\lambda\) means reduction in the residue
field of this place.

Use arithmetic Frobenius. The CM character \(\psi\) of conductor
\(\mathfrak f\) has \(\psi((\alpha))=\varepsilon(\alpha)\alpha\)
away from \(\mathfrak f\), where \(\varepsilon\) takes values in
\(\mu\) and \(\varepsilon(u)=u^{-1}\) for \(u\in\mu\)
\cite[Ch.~II, \S9]{Silverman}. The good primes \(p,\ell\) are
prime to \(\mathfrak f\). Regard \(\chi\) also as an Artin character
of ideals by evaluating it on \(\psi(\mathfrak a)\bmod m\) away
from \(m\mathfrak f\). Write \(\eta(u)=u^k\) with \(k\) odd and
take \(\phi=\varepsilon^{k-1}\) with its \emph{primitive} conductor
\((g)\), choosing \(g=1\) if \(\phi=1\). This character is even.
For \(\chi|_\mu=\eta\) one has
\[
 (\bar\psi\chi)((\alpha))
   =\bar\alpha\,\phi(\alpha)\chi(\alpha\bmod m).
\]
Here \(\bar\psi\) conjugates the values of \(\psi\).
The right side is invariant under changing generators, since
\(\phi(u)\bar u\eta(u)=1\). Assume each local character at \(p\)
has conductor exponent \(r\), as holds for unit wild exponents
when \(r\ge2\). The two coprime finite conductors give primitive
conductor \((gm)\), even if some primes of \(\mathfrak f\) disappear.
We use
\[
 V(\chi)=L(\bar\psi\chi,1)/\Omega,\qquad
 \delta_\eta=
 \begin{cases}
  4 & \phi=1,\\
  |(\OO/g\OO)^\times| & \phi\ne1 .
 \end{cases}
\]
The \(L\)-function is primitive. Omitting additional primes
\(\mathfrak v\nmid gm\) would multiply its value by factors
\(1-(\bar\psi\chi)(\mathfrak v)/N\mathfrak v\), which need not
be units at \(\lambda\).

\begin{theorem}\label{th:critical}
Suppose \(\ell\nmid p-1\), equivalently \(\ell\nmid |H|\).
Fix \(j\ge1\) and an integer \(C\ge0\) with
\(p^{3C}>p^j\delta_\eta\). Put \(h=\lfloor2r/3\rfloor-C\).
If \(j\le h\le r-1\), then for every \(s\in(\Z/p^h)^\times\)
there is a character \(\chi\) of \(H\) with
\[
 \chi|_\mu=\eta,\qquad A\equiv1\pmod{p^j},\qquad
 B\equiv sA\pmod{p^h},\qquad V(\chi)\not\equiv0\pmod\lambda .
\]
The value is algebraic and integral at \(\lambda\). The result
includes inert \(\ell\).
\end{theorem}

Only odd unit characters are treated here. The integer \(j\) in
this theorem imposes a congruence alone. There is no normalization
of \(A\) by a Galois power, and the characters selected by the two
theorems need not coincide.

\subsection{The Eisenstein--Kronecker sum}
For \(z\notin\Omega\OO\) write
\[
 Z(P_\omega(z))=E_1^*(z,\Omega\OO)
 =\left.\sum_{\nu\in\Omega\OO}
 \frac{1}{(z+\nu)|z+\nu|^{2u}}\right|_{u=0}
\]
by analytic continuation. This periodic function is odd and
\(Z([v]P)=v^{-1}Z(P)\) for \(v\in\mu\).
We use the classical Eisenstein--Kronecker identities
\cite{GS,CKLZ}, spelling out the constants for our characters.
Let \(T_a=P_\omega(a\Omega/g)\) and put
\[
 F(P)=\sum_{a\in(\OO/g\OO)^\times}\phi(a)Z(P+T_a),
\]
with \(F=Z\) when \(g=1\). Then
\begin{equation}\tag{1}\label{eq:critical}
 V(\chi)=\frac{\phi(m)\chi(g)}{wgm}
                \sum_{b\in H}\chi(b)F([b]Q).
\end{equation}

Indeed, for \(\Re u>1/2\), expand \(wL(\bar\psi\chi,1+u)\)
over generators \(\alpha\) prime to \(gm\). The summand is
\(\phi(\alpha)\chi(\alpha)/(\alpha|\alpha|^{2u})\).
Write \(\alpha=ma+gb+gm\nu\) with \(a,b\) chosen representatives
of invertible classes modulo \(g,m\), respectively, and \(\nu\in\OO\).
The character weight becomes \(\phi(m)\chi(g)\phi(a)\chi(b)\).
Scaling to the period lattice contributes
\(\Omega/(gm)\cdot|\Omega/(gm)|^{2u}\). Continuing to zero and
dividing by \(w\Omega\) proves \eqref{eq:critical}. The factor \(w\)
counts generators. No additive transform or Gauss sum occurs.
The weights here are \(\chi(b)\), in contrast to the inverse
weights for the logarithm.

\subsection{A rational function on the good fibre}
Complete the square at \(\ell\) and write
\(y^2=x^3+a_2x^2+a_4x+a_6\), \(\omega=dx/(2y)\).
The addition law is
\[
 Z(P+T)-Z(P)-Z(T)=s(P,T),
\]
where \(s(P,T)\) is the chord or tangent slope. The real-linear
terms by which \(E_1^*\) differs from Weierstrass zeta cancel
\cite[Lemma~3.2 and proof]{CKLZ}. For \(P\) of order \(m\),
summing to \([m-1]P=-P\) gives
\[
 Z(P)=-\frac1m\sum_{a=1}^{m-2}s([a]P,P).
\]
The tangent denominator \(2y(P)\) is a unit. The other denominators
are units since the reductions of \([a]P\) and \(\pm P\) are distinct
for \(2\le a\le m-2\). This proves algebraicity and integrality
for these \(Z\)-values.

When \(\phi\ne1\), the weights sum to zero. Pairing \(a\) with
\(-a\) in the addition law cancels the \(Z(T_a)\) terms and gives
\[
 G(P)=F(P)=\sum_a\phi(a)\frac{y(P)}{x(P)-x(T_a)} .
\]
The formula counts each class once, including self-opposite classes.
The pole at \(O\) cancels since the leading term is independent of
\(a\). Each pair of distinct opposite points gives simple poles
at both, with nonzero coefficients since \(\ell\ne2\). At a
two-torsion point the numerator vanishes simply and the denominator
to order two. All these points remain distinct after reduction.
Thus the reduced pole degree is \(\delta_\eta\), and evaluation at
the required \(p\)-primary points is integral.

When \(\phi=1\) use the duplication formula
\[
 G(P)=2Z(P)-Z([2]P)=-\frac{3x(P)^2+2a_2x(P)+a_4}{2y(P)} .
\]
The three nonzero two-torsion points are simple poles by separability,
and \(O\) is at most a simple pole, so the reduced pole degree is
at most four. Reindexing by \(b\mapsto2b\) gives
\[
 \sum_{b\in H}\chi(b)G([b]Q)
 =(2-\chi(2)^{-1})\sum_{b\in H}\chi(b)F([b]Q).
\]
A unit on the left forces a unit in the sum on the right by
integrality. We never need to divide by a possibly nonunit multiplier
in the proof. In both cases \(G([v]P)=\eta(v)^{-1}G(P)\) by
substitution, since \(\phi(v)=v^{1-k}\).

\subsection{Counting on the translated subgroup}
\begin{proof}[Proof of Theorem~\ref{th:critical}]
Use \(a=r-h,D_1,D_2,D',D,\theta\) from the proof of
Theorem~\ref{th:main} with the present \(j,h,s,\eta\).
Their definitions impose exactly the required character restrictions.
As \(D'\) fixes \(E[p^a]\), consider the function
\[
 W_0(Z_0)=w\sum_{d\in D'}\overline{\theta(d)}
                    \,\bar G([d]\bar Q+Z_0)
\]
on \(\wt E\), where bars denote reduction. Its pole sets for
distinct \(d\) are disjoint, since the shifts differ by nonzero
\(p\)-primary points and all poles of \(\bar G\) have order prime
to \(p\) as points of the curve. It has poles and its degree is
at most \(p^{h+j}\delta_\eta\). Each \(\bar Q+Z_0\) for
\(Z_0\in\wt E[p^a]\) still generates \(\wt E[m]\), hence equals
\([b]\bar Q\) for some \(b\in H\). None of these test arguments
gives a pole. Since \(p^{2a}\ge p^{h+3C}>p^{h+j}\delta_\eta\),
some grid value is nonzero. The unit action on \(G\) identifies
this value with
\[
 \sum_{d\in D}\overline{\theta(d)}\,\bar G([db]\bar Q)
 =\frac{1}{[H:D]}\sum_{\chi|_D=\theta}\overline{\chi(b)}^{-1}
                  \sum_{x\in H}\overline{\chi(x)}\,\bar G([x]\bar Q).
\]
The equality is orthogonality, valid here since \(\ell\nmid|H|\).
Some inner sum survives. The preceding calculation and the unit
prefactor in \eqref{eq:critical} prove the result.
\end{proof}

\section{The arithmetic component}\label{sec:arith}
Let \(B_0=\operatorname{Res}_{L_r/K} E\). Over \(L_r\) this is the
product \(E^H\). Taking the centralizer of the regular permutations
in the matrix algebra over \(K\) gives
\(\operatorname{End}^0_K B_0=K[H]\).
Let \(M_\chi=K(\chi)\) and let \(e_\chi\) be the idempotent for
the field quotient \(K[H]\to M_\chi\), \(h\mapsto\chi(h)\).
It collects the orbit over \(K\). Denote its abelian variety factor
up to \(K\)-isogeny by \(B_\chi\), and write \(\Sha\) for the
Tate--Shafarevich group.

\begin{corollary}\label{cor:sha}
For each character supplied by Theorem~\ref{th:critical},
\(B_\chi(K)\) and \(\Sha(B_\chi/K)\) are finite. Equivalently
the images in \(E(L_r)\) and \(\Sha(E/L_r)\) under a nonzero
integral multiple of \(e_\chi\) clearing its denominators are finite.
With \(\ell\nmid |H|\), the \(\lambda\)-local part of the projected
\(\Sha(E/L_r)\) is zero, using the prime of \(M_\chi\) induced
by \(\lambda\).
\end{corollary}

\begin{proof}
Use coordinates in which \(h\in H\) acts by
\((P_\sigma)\mapsto(P_{\sigma h})\), the usual Galois action on
\(E(L_r)=B_0(K)\). A Galois element \(g_0\) restricting to \(b\in H\)
acts geometrically by \((g_0P_{b^{-1}\sigma})_\sigma\).
On Tate vectors \((\chi(\sigma)x)_\sigma\) in the chosen CM embedding
this gives Serre--Tate character
\(\varphi=\psi\chi^{-1}\), hence
\(L(\bar\varphi,1)=\Omega V(\chi)\ne0\).

The regular representation gives
\(\dim B_\chi=[M_\chi:K]\), and the endomorphism algebra is the
CM field \(M_\chi\). We may arrange the full ring of integers.
Indeed if \(d\OO_{M_\chi}\) acts integrally, quotient by the sum of
the images of \(B_\chi[d]\) under \(d\alpha\) for an integral basis
of elements \(\alpha\) of \(\OO_{M_\chi}\). This \(K\)-defined
quotient replaces the complex lattice \(\Lambda_0\) by
\(\OO_{M_\chi}\Lambda_0\), on which the full order acts.
Thus \([M_\chi:\Q]=2\dim B_\chi\) and the endomorphism hypothesis
of Burungale--Flach \cite[Theorem~1.2]{BF} holds.
Their Proposition~3.1 and Remark~6 propagate nonvanishing from one
embedding to the others, since the omitted Euler factors are nonzero
by weight one. Their theorem gives finiteness of both groups.
Shapiro's lemma globally and at each place identifies the kernels
defining \(\Sha(B_0/K)\) and \(\Sha(E/L_r)\).
The integral multiple factors through the corresponding abelian
subvariety. Finiteness is invariant under isogeny by finite descent,
and on that subvariety the multiple acts by a nonzero integer.

We give the local comparison since a unit statement depends on
the period lattice. Write \(\lambda\) also for the restricted prime.
Both \(K\) and \(M_\chi\) are unramified at \(\ell\), the latter
because the order of \(\chi\) divides \(|H|\), prime to \(\ell\).
The algebra \((\OO\otimes\Z_\ell)[H]\) is finite \'etale over
\(\Z_\ell\), hence maximal. The projectors are integral there.
Clearing denominators prime to \(\ell\) in the projectors and
in the order enlargement gives isogenies of degree prime to \(\ell\).
In particular these choices preserve the local groups.

There is no \(\ell\)-torsion in \(E(L_r)\). In the split case
each CM prime component specializes to zero at a place above
the corresponding prime, where it belongs to the connected factor.
In the inert case an ordinary \'etale quotient of dimension one
over \(\F_\ell\) could not carry the action of \(\F_{\ell^2}\),
so all \(\ell\)-torsion specializes to zero. The formal logarithm
is injective on the maximal ideal of the unramified completion
for odd \(\ell\), since every higher term has valuation strictly
larger than that of the argument. This excludes both possibilities.
The product polarization gives self-duality of \(B_0\), so the
same torsion exclusion holds for the factor and its dual.

Let \(\Omega_\chi,\mathfrak a_\chi\) denote the period and ideal
of \cite[Definition~1, (21)--(22)]{BF}, taking the chosen component
of the period. With \(v_\lambda(\ell)=1\) the comparison is
\[
 v_\lambda\bigl(L(\bar\varphi,1)/\Omega_\chi\bigr)
       -v_\lambda(\mathfrak a_\chi)=v_\lambda(V(\chi)).
\]
Indeed, after local scalar extension splitting \(L_r\), the good
model of \(B_0\) splits integrally by \'etale base change.
The matrix of embeddings of an integral local basis has determinant
squared a unit discriminant. Thus the differential lattice becomes
a direct sum of copies generated by \(\omega\). Betti cycles are
already a product with each lattice identified with \(\OO\) using
\(\Omega\). The trace duals and the inverse different in the
period definition contribute only local units, since both fields
\(K,M_\chi\) are unramified at \(\ell\).
Integration in the fixed CM embedding acts by \(\Omega\) on each
coordinate. On both differentials and Betti cohomology the pullback
eigenline has coordinates proportional to \(\chi(\sigma)^{-1}\).
Applying the same integral Fourier projector to the two lattices
therefore gives a rank-one comparison: \(\Omega_\chi\) times
a local generator of \(\mathfrak a_\chi\), divided by \(\Omega\),
is an algebraic local unit. Only algebraic ratios are valued here.

By \cite[Theorem~1.2]{BF}, after the two torsion terms vanish,
\(v_\lambda(V(\chi))\) is the sum of the lengths at \(\lambda\)
of \(\Sha(B_\chi/K)\) and the finite N\'eron component groups.
These lengths are nonnegative, and the sum is zero.
\end{proof}

For historical comparison, Coates and Wiles \cite{CW} established
Mordell--Weil finiteness in the CM rank-zero setting.
Rubin \cite[Theorem~A, p.~527]{Rubin} proves that for an elliptic
curve over an imaginary quadratic field \(K\) with CM by \(K\),
\(L(E/K,1)\ne0\) implies finiteness of \(\Sha(E/K)\).
His additional prime-part assertion has separate hypotheses.
Here the projected variety can have dimension greater than one,
which is why we use \cite{BF}.

\subsection{The main open question}
Put \(\chi^c(b)=\chi(\bar b)\), conjugating the label.
Since \(E\) descends to \(\Q\), reindexing ideals gives
\[
 L(E/K,\chi,1)=L(\bar\psi\chi,1)L(\psi\chi,1)
             =\Omega^2 V(\chi)V(\chi^c).
\]
Can one choose a \emph{single} character in each prescribed slope
class for which both factors are nonzero, or even units after
normalization? This remains open here. Conjugation of the label
swaps the two exponents. Applying Theorem~\ref{th:critical} at
reciprocal slopes may select unrelated characters. For instance
in the Gaussian case \(\chi(i)=\pm i\), so inversion on character
values cannot fix \(K\). Corollary~\ref{cor:sha} concerns only
the specified CM component.

\section{A Gaussian example}
Take \(E=E_{34}:y^2=x^3-34^2x\), \(K=\Q(i)\), \(\OO=\Z[i]\)
and \(p=61=5^2+6^2\). Write \(P:\mathbb C/\OO\to E(\mathbb C)\)
for the square uniformization scaled by the positive real period,
so \([i](x,y)=(-x,iy)\) and conjugation commutes with \(P\).
Use \(Q_r=P(1/m)\).

\subsection{The function and its division values}
For \(a\in(\OO/68\OO)^\times\), let \(u(a)\in\mu\) be the unique
unit with \(u(a)a\equiv1\bmod(2+2i)\). Define
\[
 \varepsilon(a)=u(a)\left(\frac{136}{N a}\right),\qquad
 \mathcal D=\sum_{a\in(\OO/68\OO)^\times}
    \operatorname{Re}\varepsilon(a)\,[P(-a/68)] ,
\]
using the Kronecker symbol. The norm modulo \(8\) depends only on
\(a\bmod 4\), so this is well defined. The units map bijectively
to \((\OO/(2+2i))^\times\), and \(\varepsilon\) is a character
with \(\varepsilon(u)=u^{-1}\) on units.

The degree is zero by pairing \(a,-a\). The weighted sum of points
is also zero. Indeed use the Chinese remainder factors at \(4\) and
the two primes over \(17\). The odd part of the quadratic character
is the Legendre symbol of the product of the two coordinates modulo
\(17\). In each coordinate of \(\sum a\operatorname{Re}\varepsilon(a)\)
one can sum over a different odd coordinate, getting zero.
The elliptic divisor criterion therefore gives a function \(U\)
with divisor \(\mathcal D\), unique upon setting \(U(O)=1\).
The sign pairing gives \(U(-P)=U(P)^{-1}\).

For descent, at a prime ideal \((b)\) away from \(68\), Frobenius
on \(E[68]\) acts as multiplication by \(\varepsilon(b)b\).
To recall the normalization, for \(y^2=x^3-x\) CM reciprocity
gives a generator of \((b)\) \cite[Ch.~II, \S9]{Silverman}.
The \((2+2i)\)-torsion is rational over \(K\). Indeed the four
points of \(E_0[2]\), where \(E_0:y^2=x^3-x\), and the four points
with \(x=\pm i\) are rational there, and the latter double to
\((0,0)\), killed by \(1+i\). This forces the primary generator
\(u(b)b\). Twisting by \(34\) multiplies it by the quadratic
character of discriminant \(136\) on the norm. Now
\(\varepsilon(\varepsilon(b)b)=1\), so Frobenius preserves the
weights. Chebotarev gives invariance over \(K\), and complex
conjugation preserves the real weights as well. Uniqueness gives
\(U\in\Q(E)\).

Every support point has exact order \(68\). At any finite place
pass to a finite extension with good reduction, possible since
the \(j\)-invariant is integral. Each support point retains a
nontrivial prime-to-residue-characteristic component of order
a power of \(2\) or \(17\). Its reduction is disjoint from \(O\)
and from the reduction of \(Q_r\), which has \(61\)-power order.
As before, evaluation at \(O\) forces vertical multiplicity zero.
Thus \(U_r\) is a global unit.

\subsection{The two signs and the constants}
There are \(8\cdot16^2=2048\) invertible classes modulo \(68\). Exactly half have real character value, since
\(\varepsilon(i)=-i\). Hence \(|\mathcal B|=1024\), all multiplicities
are simple, and \(\mathcal B\cap[i]\mathcal B=\varnothing\).
For every odd \(\ell\ne17,61\) these sets remain disjoint on reduction.
For either \(\eta(i)=\pm i\), opposite terms reinforce in the projection.
\[
 R_\eta(P)=2R(P)+2\overline{\eta(i)}^{-1}R([i]P),\qquad
 \delta=2048(t-1).
\]
Thus both choices satisfy \eqref{eq:unit}, including at inert primes.
The logarithmic valuation is one except possibly at \(3,5\),
where the bound is three.

For \(7\le\ell\le73\), excluding \(17,61\), we have
\(\ell^{60}\equiv1\bmod 60\cdot61\).
The following entries are \(b_\ell=((\ell^{60}-1)/61)\bmod61\),
computed by powering modulo \(61^2\).
\[
\begin{array}{c|rrrrrrrr}
 \ell&7&11&13&19&23&29&31&37\\
 b_\ell&40&1&49&44&11&18&24&27\\ \hline
 \ell&41&43&47&53&59&67&71&73\\
 b_\ell&46&18&2&9&6&59&19&29
\end{array}
\]
All are nonzero, giving \(j=1\) with \(f=60\).
Since \(2048(73^2-1)<61^5\), condition \eqref{eq:C} holds with
\(C=2\). For each \(r\ge5\) and each sign we obtain every unit
slope modulo \(61^{\lfloor2r/3\rfloor-2}\), with depth zero after
normalization.

\subsection{Critical values at 61}
Here \(\omega=dx/(2y)\), and \(\Omega\) is the positive real
period, so \(P_\omega(z)=P(z/\Omega)\). The character
\(\varepsilon\) above is the finite part of \(\psi\).
For \(\eta(i)=i\) we have \(\phi=1\). For \(\eta(i)=-i\)
we have \(\phi=\varepsilon^2\), of conductor \((2)\). Indeed the
quadratic twist disappears on squaring, and the primary multiplier
is determined up to sign modulo \(2\). The two invertible classes
\(1,i\) have weights \(1,-1\), and the smaller modulus \((1+i)\)
has trivial unit group. Since \(P(1/2)=(34,0)\) and
\(P(i/2)=(-34,0)\), the two functions are
\[
 G_+(P)=-\frac{3x^2-34^2}{2y},\qquad
 G_-(P)=\frac{y}{x-34}-\frac{y}{x+34}=\frac{68x}{y}.
\]
Thus \(\delta_\eta=4,2\), respectively. With \(j=1\) the least
nonnegative \(C\) satisfying the uniform degree inequality of
Theorem~\ref{th:critical} is \(1\), since \(61^3>4\cdot61\)
and \(1<2\cdot61\). This is minimal for that bound.
The first level with \(h\ge1\) is \(r=3\). Both signs work for
every odd good \(\ell\ne61\) except \(3,5\), including inert primes.

\subsection{Two finite-field evaluations}
The following checks at \(r=1,2\) test \eqref{eq:critical} below
the first level of the coverage theorem. Put \(n=60m/61\) and
\(I=2^{n/4}\bmod m\). In the two coordinates \(i\mapsto I,-I\),
write \(b=(2^u,2^v)\) and
\(\chi_{a,d}(b)=\zeta_n^{au+dv}\). These are exponents of the
whole character in base two. At \(r=1\) there is no wild slope.
At \(r=2\) the slope is \(d/a\bmod61\) since restriction to the
generator \(1+61\) multiplies both exponents by the same unit.

\begin{center}
\small
\begin{tabular}{rrrrl}
\hline
\(m\)&\(\ell\)&\(\bar i\)&\(\bar\zeta_n\)&\(\bar Q\)\\ \hline
61&1460341&1709&268871&\((595137,252879)\)\\
3721&996855901&44651&485018252&\((521179637,704312909)\)\\ \hline
\end{tabular}
\end{center}

Bars in the table denote reduction. Both points generate the
CM torsion module, as checked by projecting to the two eigendirections
of \(i\), or by checking independence of \([m/61]Q\) and its
\(i\)-multiple on \(E[61]\). Injectivity of good reduction and
the full division group allow a place with the specified reduction
of \(Q\). Choose \(\zeta_n\) by its reduction after fixing this place.
In each row \(2\) has order \(n\) modulo \(m\), and the displayed
root has order \(n\) with \(\bar\zeta_n^{n/4}=\bar i\).
Transposition swaps the signs and gives \(\chi^c\).

\begin{center}
\begin{tabular}{rcrr}
\hline
\(m\)&\((a,d)\)&\(V(\chi_{a,d})\bmod\lambda\)&
\(V(\chi_{d,a})\bmod\lambda\)\\ \hline
61&\((2,1)\)&171454&337856\\
61&\((3,2)\)&775012&201714\\
61&\((4,3)\)&1187114&906300\\
61&\((5,4)\)&434116&3584\\ \hline
3721&\((2,1)\)&208410836&937903875\\
3721&\((3,2)\)&926465986&177986031\\
3721&\((4,3)\)&645352498&901124966\\
3721&\((5,4)\)&101807122&17583582\\ \hline
\end{tabular}
\end{center}

A C++ implementation traversed the two eigendirections by doubling
and summed \(G_+\) and \(G_-\) with the indicated characters.
For the positive sign it divided by \(4m(2-\chi(2)^{-1})\),
checking invertibility first. For the negative sign it multiplied
by \(\chi(2)/(8m)\). Independently, a Python implementation recovered
\(Z(Q)\) by binary addition to \([m-1]Q=-Q\), built the axes
generated by \(Q,[i]Q\) and summed one representative per unit
orbit. It evaluated the two half-period shifts separately and used
no duplication multiplier. Both computations gave the same sixteen
residues. Both factors survive in each displayed pair.

\section{Comparison with earlier work}
\subsection{What coverage of slopes implies}
View wild characters as torsion points
\((\zeta_q^A,\zeta_q^B)\) in \(\G_m^2\) over characteristic zero.
For either Theorem~\ref{th:main} or Theorem~\ref{th:critical}
the successful points are Zariski dense,
even if only one is retained per class at each level.
Indeed by Laurent's theorem \cite{Laurent} the torsion points in a
proper closed subset lie in finitely many torsion cosets, each
contained in an equation \(x^u y^v=\xi\) with \((u,v)\ne(0,0)\)
and \(\xi\) of finite order. Only \(p\)-power orders \(p^k\) can
occur here. Such an equation forces
\[
 u+v(B/A)\equiv0\pmod{p^{r-1-k}}
\]
for large \(r\). If \(v=0\) this becomes impossible. Otherwise it
fixes at most one class modulo \(p^h\) once
\(r-1-k-v_p(v)\ge h\). Finitely many cosets cannot cover all
\(\varphi(p^h)\) classes.

Conversely, take one point per level with \(A=1\) and \(B\) the
reduction of a fixed \(p\)-adic unit outside \(\Q\). No fixed equation
as above can hold infinitely often, since that would give a rational
linear relation between one and this unit. Laurent's theorem again
gives density. Thus density alone does not give the distribution
asserted here.

\subsection{The closest comparison}
Kundu and Lei \cite{KL} study the full two-variable tower.
Their conductor prime \(q\) plays the role of our \(p\), and their
valuation prime \(p\) that of our \(\ell\). The proof of their
Theorem~4.6 uses the same degree count on torsion points.
Their Theorem~5.1 gives a Zariski dense set on which the valuation
of a transform equals that of the defining rational function.
It assumes a measure supported on pairs of units with invariance
under the unit actions specified there. In particular the simultaneous
sign is invariant, whereas our \(R\) is odd. Their setting requires
the valuation prime to split and to be prime to \(6\), among other
conditions.

Their Theorems A and B treat a range of critical weights
\((k,j)\) with \(0\le-j<k\), for a fixed Hecke character of
conductor prime to the two primes and twists on the
\(\Z_p^2\)-extension in our notation. Theorem A gives constant
valuation on a Zariski dense set. Theorem B gives valuation zero
for \(j=0\) under their condition (7.1). They assume in particular
that the tower prime is at least five, its two primes are principal
and it does not divide the specified ray class degree.
Their Definition~6.2 distinguishes primitive and imprimitive
values. Their calculation in Lemmas~6.9--6.10 removes Euler
factors at the auxiliary modulus in \(L_{\mathfrak h}\) and
controls a separate auxiliary multiplier. Formula~\eqref{eq:critical}
uses the primitive conductor after cancellation.

The twisting families are disjoint at the tower prime. Their
pro-\(p\) twists have trivial tame restriction there and the base
character is unramified there. Our odd restriction to \(\mu\)
forces a nontrivial tame component at at least one of the two primes
above \(p\), since \(\mu\) lies in the product of the tame groups.
Absorbing this restriction into their fixed character would violate
their conductor hypothesis. We treat only weight one and do not
prescribe the entire tame character. We obtain every unit slope
class at growing depth and allow inert \(\ell\).
These results are incomparable. Theorem~\ref{th:critical} is a
quantitative variant built from the classical Eisenstein--Kronecker
formula and a standard degree count. We did not find this form of
the finite-level assertion in the works considered.

\subsection{Other directions}
Washington's results \cite{Washington} concern the cyclotomic tower.
The rational-function method goes back to Sinnott \cite{Sinnott}.
Hida \cite{Hida} and Finis \cite{Finis} study anticyclotomic variation
of Hecke values. The cyclotomic and anticyclotomic directions each
give a single line in the two-variable setting. Lamplugh \cite{Lamplugh}
and Tanaka \cite{Tanaka} treat variation at one of the two primes
above the conductor prime, with Tanaka extending the range of critical
weights. This direction is excluded by requiring both exponents to
be units. In a tower ramified at one prime above a split \(p>3\),
Gillard \cite[Th.~3.4, p.~90]{Gillard} proves that the Iwasawa module
\(\Gal(M_\infty/F_\infty)\) in his notation has no \(\Z_p\)-torsion,
which implies \(\mu=0\). Burungale and Hida
\cite{BH} study relations between \(\mu\)-invariants of \(p\)-adic
\(L\)-functions. The \(\mu\)-invariant
question concerns divisibility at the prime of the tower, whereas
our two primes are distinct.

\section*{Acknowledgements}
The author directed the project and selected the scope of the paper.
OpenAI Codex and Anthropic Claude Code assisted substantially in the
mathematical exploration, drafting and checking arguments, numerical
checks, literature searches and preparation of the manuscript.
The first AI audit reconstructed the Gaussian logarithmic argument.
The second checked the general theorem and its integral consequences.
The third independently derived the critical-value formula, checked
the slope argument and the application of Burungale--Flach, and
verified the numerical examples. The author takes responsibility
for the text. Independent human verification remains desirable.

\end{document}